\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={The Cost of Forgetting: Sharp Memory Rates for Exact Reset},
  pdfauthor={John Tripodo},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{The Cost of Forgetting: Sharp Memory Rates for Exact Reset}
\author{John Tripodo}
\date{}

\ifPDFTeX
\DeclareUnicodeCharacter{00B2}{\ensuremath{{}^2}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{2082}{\ensuremath{{}_2}}
\DeclareUnicodeCharacter{221A}{\ensuremath{\surd}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\leq}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\geq}}
\DeclareUnicodeCharacter{2211}{\ensuremath{\sum}}
\DeclareUnicodeCharacter{03BC}{\ensuremath{\mu}}
\DeclareUnicodeCharacter{03C0}{\ensuremath{\pi}}
\DeclareUnicodeCharacter{03A8}{\ensuremath{\Psi}}
\DeclareUnicodeCharacter{0394}{\ensuremath{\Delta}}
\DeclareUnicodeCharacter{2080}{\ensuremath{{}_0}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{00B3}{\ensuremath{{}^3}}
\DeclareUnicodeCharacter{03B3}{\ensuremath{\gamma}}
\DeclareUnicodeCharacter{21A6}{\ensuremath{\mapsto}}
\DeclareUnicodeCharacter{03A6}{\ensuremath{\Phi}}
\DeclareUnicodeCharacter{03C1}{\ensuremath{\rho}}
\DeclareUnicodeCharacter{03C4}{\ensuremath{\tau}}
\DeclareUnicodeCharacter{222B}{\ensuremath{\int}}
\DeclareUnicodeCharacter{00B9}{\ensuremath{{}^1}}
\DeclareUnicodeCharacter{03A3}{\ensuremath{\Sigma}}
\DeclareUnicodeCharacter{2074}{\ensuremath{{}^4}}
\DeclareUnicodeCharacter{03C3}{\ensuremath{\sigma}}
\DeclareUnicodeCharacter{03B2}{\ensuremath{\beta}}
\DeclareUnicodeCharacter{2081}{\ensuremath{{}_1}}
\DeclareUnicodeCharacter{03BB}{\ensuremath{\lambda}}
\DeclareUnicodeCharacter{230A}{\ensuremath{\lfloor}}
\DeclareUnicodeCharacter{230B}{\ensuremath{\rfloor}}
\DeclareUnicodeCharacter{221E}{\ensuremath{\infty}}
\DeclareUnicodeCharacter{2308}{\ensuremath{\lceil}}
\DeclareUnicodeCharacter{2309}{\ensuremath{\rceil}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2077}{\ensuremath{{}^7}}
\DeclareUnicodeCharacter{2079}{\ensuremath{{}^9}}
\DeclareUnicodeCharacter{208A}{\ensuremath{{}_+}}
\DeclareUnicodeCharacter{00B7}{\ensuremath{\cdot}}
\DeclareUnicodeCharacter{1D40}{\ensuremath{{}^{\mathrm{T}}}}
\DeclareUnicodeCharacter{03C9}{\ensuremath{\omega}}
\DeclareUnicodeCharacter{03A0}{\ensuremath{\Pi}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\DeclareUnicodeCharacter{03BD}{\ensuremath{\nu}}
\fi
\begin{document}
\maketitle
\begin{abstract}
We determine how much memory a stationary process needs to retain a
binary signal immediately before it resets its entire state.
Lean verifies only the two finite-horizon converses, for classical
stationary entropy and tracial quantum log dimension; the matching
constructions are proved in writing, not formalized here.
A single transition is repeated. A balanced binary readout has squared
retention \(v\) after \(m-1\) steps, and every initial state is reset to
stationarity at step \(m\). Let \(C\) be the greatest convex minorant on
\([0,1]\) of \(v\mapsto f(v^{1/4})\), where
\(f(s)=(\ln 2)[1-h_2((1-s)/2)]\) and \(h_2\) is binary entropy in bits.
For each fixed \(v\), the optimal asymptotic rates are \(C(v)/\ln 2\)
classical bits per step (counting states) and \(C(v)/(2\ln 2)\) tracial
physical qubits per step, with all timing and auxiliary memory counted.
The envelope replaces the proposed linear law while preserving the
factor of two. No nontracial rate or measured-only reset equivalence is
asserted.
\end{abstract}

{
\setcounter{tocdepth}{3}
\tableofcontents
}
\section{Model and result}\label{model-and-result}

The horizon is a positive integer. A different device may be designed
for each horizon, but its transition does not depend on time. In the
classical model a finite stochastic matrix \(P\) has invariant law
\(\pi\), and \(P^m\) has every row equal to \(\pi\). The readout is a
fixed balanced sign \(X:S\to\{-1,1\}\); its retention is
\(v=\sum_x\pi_x[(P^{m-1}X)(x)]^2\). The classical finite resource is
\(\log_2|S|\), for which stationary entropy is a lower bound. Null
stationary states are allowed.

In the quantum model let \(Q:M_d(\mathbb C)\to M_d(\mathbb C)\) be a
bistochastic channel in the Heisenberg convention, with
\(\tau=\mathrm{Tr}/d\). Full reset is \(Q^m(A)=\tau(A)I\) for all \(A\),
equivalently reset of all density matrices by the trace adjoint. The
readout is a balanced Hermitian involution \(X\), and
\(v=\tau[(Q^{m-1}X)^2]\). We count \(\log_2 d\) physical qubits,
including controls encoded in matrix blocks. No externally supplied
persistent clock, memory or reference participates in readout.
Independent new randomness at an update is allowed.

Write \(f(s)=((1+s)\ln(1+s)+(1-s)\ln(1-s))/2\), continuously extended to
the endpoints, and let \(C\) be the greatest convex minorant of
\(v\mapsto f(v^{1/4})\) on \([0,1]\). The exact positive breakpoint is
\(v_*=s_*^4\), where \(s_*\) is the unique interior solution of
\(s_*f'(s_*)=4f(s_*)\). Thus \[
 C(v)=\begin{cases}
 v\,f(s_*)/s_*^4,&0\le v\le v_*,\\
 f(v^{1/4}),&v_*\le v\le1.
 \end{cases}
\]

\textbf{Theorem (full-reset rate).} In nats the finite-horizon converse
is \(H(\pi)\ge mC(v)\) in the classical model and \(2\ln d\ge mC(v)\)
for quantum tracial memories. For each fixed exact \(v\), the
asymptotically optimal rates are \(C(v)/\ln 2\) bits and
\(C(v)/(2\ln 2)\) physical qubits per step. In the classical upper bound
we count states, not merely entropy.
The law is exact and the gain is small: \(s_*\approx0.990611\) and
\(v_*\approx0.962969\). On \([0,v_*]\) the optimal classical rate is
approximately \(0.99373\,v\) bits per step, with half as many physical
qubits per step in the tracial quantum model. The maximum relative
reduction from the proposed linear rates is about \(0.63\%\), and the
exact and proposed rates agree at \(v=1\).

The only proposed Lean registration endpoints are the finite nats/bits
classical entropy inequality and the finite tracial quantum
physical-memory inequality, under the model hypotheses above. The
cardinality consequence is not a proposed endpoint. The achievability
proofs below are written mathematics, not Lean-verified. No nontracial
optimality claim is made. In particular, both full-device reset and the
choice of the norm in the retention matter.

\subsection*{Formal verification crosswalk}

\noindent
\begin{tabular}{@{}p{.17\linewidth}p{.61\linewidth}p{.16\linewidth}@{}}
\hline
Result & Exact Lean declaration & Status \\
\hline
Theorem 1 & {\small\ttfamily ForgettingClassicalConcreteConverse.\newline classical\_full\_reset\_bound} & Lean converse \\
Theorem 2 & {\small\ttfamily ForgettingQuantum.PhysicalRate.\newline quantum\_tracial\_density\_reset\_bound} & Lean converse \\
\hline
\end{tabular}

\medskip
The registration endpoints are precisely these two finite converse
inequalities. Both declarations are in the frozen Lean export at commit:\par
\noindent \texttt{9a810783d4a4fc174247c7d4e8a22d1b2e1dca7d}.\par
The written achievability and asymptotic rate identification are not
formalized here.

\section{Related work and what is being
optimized}\label{related-work-and-what-is-being-optimized}

\begin{itemize}
\tightlist
\item
  \href{https://doi.org/10.1103/PhysRevLett.103.094101}{Crutchfield,
  Ellison and Mahoney, Time's Barbed Arrow} distinguish information
  stored in a predictive state from mutual information between past and
  future. \href{https://arxiv.org/abs/1102.1994}{Gu, Wiesner, Rieper and
  Vedral} show that a quantum realization can reduce predictive memory
  for classical processes. These distinctions matter here. We minimize
  the size of a complete device over all chains or channels with two
  constraints on their powers, allowing the observed process to vary.
  Our entropy lower bound for a stationary chain holds without
  causal-state minimality.
\item
  \href{https://cris.tau.ac.il/en/publications/markov-chains-with-finite-convergence-time-2/}{Brosh
  and Gerchak, Markov Chains with finite convergence time} study equal
  stationary rows and the minimal polynomial.
  \href{https://www.math.cmu.edu/~af1p/Teaching/MCC17/Papers/propp_wilson.pdf}{Propp
  and Wilson, Exact Sampling with Coupled Markov Chains} achieve exact
  simulation through past couplings. Here the deadline is deterministic.
  The classical converse uses conditional independence from the
  transition law itself, so no coalescing grand coupling or pathwise
  window representation is assumed.
\item
  \href{https://arxiv.org/abs/1205.0693}{Ahlbrecht, Richter and Werner}
  give the depolarizing root-order bound d²−1.
  \href{https://arxiv.org/abs/1812.08123}{Bhat, Hillier, Mallick and
  Vijaya Kumar} treat roots of completely positive maps, including
  dependence on the support of the reset state.
  \href{https://arxiv.org/abs/0909.5347}{Sanz et al.} bound a
  primitivity index for reaching full rank. Positive output rank permits
  residual input dependence. Our additional condition concerns a fixed
  nonvanishing penultimate binary signal. We restrict the main theorem
  to normalized trace.
\end{itemize}

\subsection{Resource accounting}\label{resource-accounting}

\begin{itemize}
\tightlist
\item
  \href{https://doi.org/10.1147/rd.53.0183}{Landauer} and
  \href{https://arxiv.org/abs/1306.4352}{Reeb and Wolf} study the
  thermodynamic accounting of entropy decrease and heat. The rates here
  are memory dimensions per tick of a deadline, with no Hamiltonian,
  bath or energy model. No bound on work or heat follows directly.
\item
  \href{https://doi.org/10.1103/PhysRevLett.69.2881}{Bennett and
  Wiesner} exploit joint access to an entangled pair in dense coding.
  Here a purifying reference prices 2 log d in the converse. The
  achievability proof pairs operator generators inside the counted
  memory. No free entangled register, external clock or access to a
  second particle at readout is assumed.
\item
  Classical binary lossy source coding supplies the familiar 1−h₂(p)
  expression. A related use of linear codes for compression and channel
  simulation is
  \href{https://arxiv.org/abs/2506.09239}{Rejection-Sampled Linear
  Codes}. Our proofs explicitly establish the average coset leader and
  two-sided triangular estimates they need. The exact
  mixed-prefix/suffix law and the full-algebra reset are separate
  obligations.
\end{itemize}

\section{Classical converse}\label{classical-converse}

Use natural logarithms. Let

\begin{verbatim}
f(s) = [(1+s) ln(1+s) + (1−s) ln(1−s)] / 2,
g(t) = f(√t),        L(t) = f(t^(1/4)),       0 ≤ t ≤ 1.
\end{verbatim}

Use continuous endpoint values. Denote the lower convex envelope of L by
C. It is increasing, C(0)=0. A formula for C is given at the end.

\subsection{The local lemma}\label{the-local-lemma}

Suppose U--M--Y form a finite Markov chain and Y is a sign of any bias.
Write W=Var(E{[}Y\textbar U{]}). Then

\begin{verbatim}
I(U;M) + I(M;Y) ≥ 2 C(W).                                         (1)
\end{verbatim}

\textbf{Reduction to a binary latent variable.} Put
h=E{[}Y\textbar M{]}. We have I(U;M)≥I(U;h), I(M;Y)=E f(h)−f(Eh), and
E{[}Y\textbar U{]}=E{[}h\textbar U{]}. Fix the conditional channel U
given h and fix the mean t of h. Vary its input probabilities p on the
original support with this prescribed mean. The functional

\begin{verbatim}
I(h;U) + E f(h) − f(t) − 2 C(Var(E[h|U]))
\end{verbatim}

is concave in p.~Indeed mutual information is concave in the input for a
fixed channel by the output entropy formula. The variance is convex in p
because it equals

\begin{verbatim}
∑_u (∑_h p_h K(u|h) h)² / (∑_h p_h K(u|h)) − t²
\end{verbatim}

for K the fixed channel, and the perspective of a square is convex, with
zero when both numerator and denominator vanish. C is increasing convex.
Thus the minimum is attained at a vertex of the probability polytope.
Each vertex has support of size at most two since there are only two
affine constraints. A singleton is trivial.

\textbf{Cost of the first channel.} Write h=b+a S with S a sign of mean
μ and a\textgreater0. We can assume \textbar μ\textbar\textless1 and
write l=1−μ². Then W=a² Var(E{[}S\textbar U{]})≤a²l. By Jensen's
inequality and the entropy of a sign,

\begin{verbatim}
I(h;U) ≥ g(μ²+W/a²) − g(μ²) ≥ l g(W/(a²l)).                      (2)
\end{verbatim}

Indeed g is increasing convex by its positive power series. For 0≤z≤1,
integrate l g'(μ²+l x) ≥ l g'(x) from x=0 to z, using continuity at z=1.

\textbf{Cost of the second channel.} For any choice of the two values in
{[}−1,1{]},

\begin{verbatim}
E f(b+a S) − f(b+a μ) ≥ l f(a).                                  (3)
\end{verbatim}

Here is the geometric reason. Let u=b−a, w=b+a and t=b+aμ. The Jensen
gap on the left is the integral of f'`(x) against the triangular kernel
supported on {[}u,w{]}, linear on either side of t and vanishing at the
endpoints. Its left slope is (1−μ)/2, its right slope is −(1+μ)/2 and
its height is al/2, as follows by integrating the Taylor remainders
about t. After division by l every horizontal slice at height r between
zero and a/2 has length 2a−4r, independent of b and μ. The weight
f''(x)=1/(1−x²) is even and increases with \textbar x\textbar. The
centered interval minimizes its integral over intervals of given length:
shift any interval toward the origin and compare the endpoint values.
Integrating the slices proves the minimum is attained by the centered
symmetric tent (b=μ=0). This gives (3). Endpoint values follow by
continuity, contracting the two locations toward zero first.

\textbf{Combination.} By (2) and (3),

\begin{verbatim}
I(h;U)+E f(h)−f(t)
≥ l [ g(W/(a²l)) + g(a²) ]
≥ 2l g(√(W/l)) = 2l L(W/l) ≥ 2 C(W).
\end{verbatim}

The middle inequality follows from convexity, monotonicity and
arithmetic--geometric mean. The last follows from C(0)=0, convexity and
C≤L. This proves (1). The elementary curve L is attained in the local
problem by an unbiased latent sign with two independent symmetric noisy
copies of common correlation \(W^{1/4}\) with it. Convexification occurs
after mixing contexts.

\subsection{Theorem 1. Classical finite-horizon converse}\label{global-theorem}

Let the stationary finite Markov chain (X\_i) have transition P with
\(P^m=\mathbf{1}\pi\), where π is its stationary law, and let Y be a balanced sign
of X\_\{m−1\}. Set F=E{[}Y\textbar X\_0{]} and v=E F². Then for each
\(m\ge1\),
\[
 H(\pi)\ge mC(v),\qquad \frac{H(\pi)}{\ln2}\ge\frac{mC(v)}{\ln2}.
 \tag{4}
\]

Write Ψ\_j=I(X\_0;X\_j), Δ\_j=Ψ\_j−Ψ\_\{j+1\}. Fix i between zero and
m−1 and set

\begin{verbatim}
C₀=X_{−1},   A=X_0,   M=X_i,   B=X_{m−1},   Z=X_m.
\end{verbatim}

These variables are in Markov order. Degenerate coincident endpoints are
allowed. Full reset makes A independent of Z and C₀ independent of B. In
fact (C₀,A) is independent of Z and C₀ is independent of (B,Z). The
chain rule, stationarity and conditional independences give exactly

\begin{verbatim}
Δ_i = I(A;M | C₀) = I(A;M | C₀,Z),
Δ_{m−1−i} = I(M;B | Z) = I(M;B | C₀,Z).
\end{verbatim}

For example, adding Z to the conditioning on the first line changes the
information by I(A;Z\textbar C₀,M)−I(A;Z\textbar C₀), both zero. Adding
C₀ on the second line works with I(C₀;B\textbar M,Z)−I(C₀;B\textbar Z).
This simultaneous conditioning is the point of full reset.

Condition on C₀,Z. The conditional variables A--M--Y still form a Markov
chain because the joint law factors on either side of M even with both
endpoints fixed. Apply (1) and conditional data processing B→Y. The sum
of paired drops is at least 2 E C(W\_\{C₀,Z\}), where

\begin{verbatim}
W_{C₀,Z}= Var(E[Y|A,C₀,Z] | C₀,Z).
\end{verbatim}

For D=E{[}Y\textbar A,C₀,Z{]}−E{[}Y\textbar C₀,Z{]}, we have
E{[}D\textbar A{]}=F, since E{[}Y\textbar C₀,Z{]}=E{[}Y\textbar Z{]} and
A is independent of Z while E Y=0. Thus E W\_\{C₀,Z\}=E D² ≥ E F²=v.
Jensen and monotonicity show the paired sum is at least 2 C(v). Sum over
i and use Ψ₀=H(π), Ψ\_m=0 to obtain (4).

\subsection{Explicit envelope}\label{explicit-envelope}

Let \(s_*\) be the unique interior root of \(s\operatorname{atanh}s=4f(s)\),
and put \(v_*=s_*^4\). The formula for \(C\) is stated in the theorem.
Indeed, \((s\operatorname{atanh}s-4f(s))/s^2\) has constant term \(-1\),
zero \(s^2\) coefficient, and strictly positive higher even coefficients
by \(f(s)=\sum_{j\ge1}s^{2j}/[2j(2j-1)]\). It diverges at \(1\), proving
uniqueness and that \(L(v)/v\) achieves its minimum at \(v_*\). The sign
of \(L''(s^4)\) is the sign of \(s/(1-s^2)-3\operatorname{atanh}s\), the
derivative of \(s\operatorname{atanh}s-4f(s)\). It is positive for
\(s\ge s_*\) by the same series. The line from the origin to \(L(v_*)\)
is tangent and lies below \(L\), and \(L\) is convex thereafter. The
candidate is maximal by convexity between \(0\) and \(v_*\).
Monotonicity is immediate.

\section{Tracial quantum converse}\label{tracial-quantum-converse}

Natural logarithms. No commutation is assumed for the propagated
observables.

\subsection{Theorem 2. Tracial quantum finite-horizon converse}\label{theorem}

For a bistochastic quantum channel \(Q\) on observables of dimension
\(d\), its trace adjoint \(\Phi\), normalized trace \(\tau\), and a
balanced Hermitian sign \(X\), put \(B=Q^{m-1}X\) and \(v=\tau(B^2)\).
If \(Q^m(A)=\tau(A)I\) for every \(A\), then
\[
 2\ln d\ge m C(v),\qquad
 C=\operatorname{conv}_{[0,1]}\bigl(v\mapsto f(v^{1/4})\bigr).
\]
Here \(f(s)=((1+s)\ln(1+s)+(1-s)\ln(1-s))/2\). Thus the physical
cost in qubits per tick is at least \(C(v)/(2\ln 2)\), including \(m=1\).
For \(s\in[s_*,1)\), where \(s_*\) is the unique positive interior root
of \(s\operatorname{atanh}s=4f(s)\), set

\begin{verbatim}
h=atanh s,   J=f(s),   t₀=s³,   K=h/t₀,   D=hs/2−2J ≥ 0,   L=hs/2−J=J+D.
\end{verbatim}

The explicit envelope in the classical converse shows that the lines
\(Kv/4-D/2\) are precisely the supporting tangents generating \(C\),
including the linear segment. We prove that every complementary pair
of information drops has sum at least \(Kv/2-D\).

\subsection{A scalar inequality with a free linear
term}\label{a-scalar-inequality-with-a-free-linear-term}

Let d(r\textbar\textbar z) be relative entropy of signs with respective
means r and z, in nats. For each z in {[}−1,1{]} there exists a finite
real γ(z) such that for \textbf{every real x}

\begin{verbatim}
log(cosh(hx)+z sinh(hx)) ≤ D + 2J |x| + L x² + γ(z)x.              (1)
\end{verbatim}

Take r,w in {[}−1,1{]} and put a=\textbar r−w\textbar/2. Then

\begin{verbatim}
√(d(r||z)+D) + √(d(w||z)+D) ≥ 2√(f(a)+D).                        (2)
\end{verbatim}

Indeed, the square on the left is the infimum over \(0<p<1\) of
\[
 \frac{d(r\mathbin\Vert z)+D}{1-p}+\frac{d(w\mathbin\Vert z)+D}{p}.
\]
Multiplying by \(p(1-p)\) and minimizing in \(z\) puts \(z=pr+(1-p)w\).
This gives the Jensen gap \(pf(r)+(1-p)f(w)-f(pr+(1-p)w)\), plus \(D\).
The triangular-kernel inequality (3) of the classical converse bounds
the result below by \(4p(1-p)f(a)+D\). Divide back, using \(4p(1-p)\le1\).
This proves (2), including endpoints by limits.

The function a↦√(f(a)+D) is convex on {[}0,1{]}. By the positive power
series for f it is the Euclidean norm of a vector with coordinates √D
and \ensuremath{a^{l}}/√(2l(2l−1)), l≥1, each nonnegative convex. Use finite
truncation and limits. Its tangent at s gives

\begin{verbatim}
h a ≤ 2J + 2√L √(f(a)+D),
\end{verbatim}

using L=f(s)+D and hs−2L=2J. In conjunction with (2), for all r,w,

\begin{verbatim}
h r − 2J − 2√L √(d(r||z)+D) ≤ h w + 2J + 2√L √(d(w||z)+D).
\end{verbatim}

Choose γ(z) between the supremum of the left side and infimum of the
right side. They are finite by taking r=w=z and the bounded linear
terms. Thus \textbar hr−γ(z)\textbar{} ≤ 2J + 2√L
√(d(r\textbar\textbar z)+D). Multiply by \textbar x\textbar{} and use
2ab≤a²+b². Maximizing hrx−d(r\textbar\textbar z) over r gives (1) by the
binary Gibbs formula. Only finitely many z will occur.

\subsection{One middle measurement}\label{one-middle-measurement}

Write Ψ\_j for the mutual information of the output of \ensuremath{Φ^{j}} with a
maximally entangled input reference. The losses Δ\_j=Ψ\_j−Ψ\_\{j+1\} are
unchanged by swapping Q and Φ. Indeed the two normalized Choi states are
full transposes after swapping factors, by vectorizing adjoint Kraus
operators.

For any orthonormal basis with rank-one projections P\_i put
ρ\_i=\ensuremath{Q^{j}}(P\_i). We have

\begin{verbatim}
Δ_j ≥ mean_i [ S(Qρ_i)−S(ρ_i) ].                               (3)
\end{verbatim}

Use the reversed channel on states. By a Stinespring isometry for the
last tick the loss is the conditional mutual information of the
reference with the final environment given the final output. Measuring
the reference in the conjugate basis cannot increase this. The
probabilities are uniform, with conditional states ρ\_i just before that
tick. Both average states are tracial. This proves (3). The same
reasoning holds in the forward direction.

Fix j+k=m−1. Choose the basis of (3) as any eigenbasis of T=\ensuremath{Φ^{j}} B,
with eigenvalues t\_i. Use \textbf{the same} basis in the forward
estimate for Δ\_k. Put x\_i=t\_i/t₀.

\subsection{The first charge is a classical relative
entropy}\label{the-first-charge-is-a-classical-relative-entropy}

Let E\_b denote the spectral projections of B. Define probability laws
on its eigenvalues

\begin{verbatim}
p_i(b)=Tr ρ_i E_b,           q_i(b)=Tr (Qρ_i) Q(E_b).
\end{verbatim}

Their means are t\_i and zero, respectively, the latter by QB=0. Their
averages over i coincide with the spectral law τ E\_b, so both average
second moments are v. For any strictly positive function a on the
spectrum, relative entropy data processing comparing ρ\_i to the
normalized a(B) gives

\begin{verbatim}
S(Qρ_i)−S(ρ_i) ≥ Tr ρ_i log a(B) − Tr (Qρ_i) log Q(a(B))
                ≥ E_{p_i} log a − log E_{q_i} a.
\end{verbatim}

The second step is ordinary Jensen in the eigenbasis of Q(a(B)).
Optimizing over a gives the classical KL divergence
D\_KL(p\_i\textbar\textbar q\_i), finite by this same inequality.

Let p=p\_i, q=q\_i, t=t\_i, μ\_u=(1−u)q+up, 0\textless u\textless1. The
second derivative of negative entropy along this segment gives

\begin{verbatim}
D_KL(p||q)=∫₀¹ (1−u) Σ_b (p(b)−q(b))²/μ_u(b) du.
\end{verbatim}

Omit common zero entries and use limits at the endpoints. Center b by
its μ\_u mean ut. Completing the square with any real l gives the lower
bound 2lt−l² Var\_\{μ\_u\}(b) for the sum inside this integral. Choose

\begin{verbatim}
l=sign(t) t₀ / [s⁴(1−s²u²)]
\end{verbatim}

with either sign at zero. After averaging over i, the variance term
before multiplication by l² is v−u² mean\_i t\_i². This equality uses
both second moments and is why the two possibly noncommuting tests p\_i
and q\_i suffice.

For r=1−s²u², the integrals over {[}0,1{]} of (1−u)/r, (1−u)/r² and
(1−u)u²/r² are J/s², h/(2s) and L/s⁴. The first follows by integrating
the geometric series. Differentiate it in s² to obtain the third, and
add s² times the third to the first to obtain the second. Substitution
in (3) yields

\begin{verbatim}
Δ_j ≥ mean_i [2J |x_i| + L x_i²] − K v/2.                        (4)
\end{verbatim}

\subsection{The opposite charge and
cancellation}\label{the-opposite-charge-and-cancellation}

In (3) for the opposite direction let σ\_i=\ensuremath{Φ^{k}}(P\_i) and apply
relative entropy data processing to σ\_i against the normalized exp(h
x\_i X) under Φ. Since X²=I, the logarithm of its unnormalized forward
image is log(cosh(h x\_i)I+sinh(h x\_i)ΦX). Consequently

\begin{verbatim}
Δ_k ≥ mean_i [ h x_i Tr(σ_i X)
           − Tr((Φσ_i) log(cosh(h x_i)I+sinh(h x_i)ΦX)) ].
\end{verbatim}

The first term averages to K τ((\ensuremath{Φ^{k}} T)X)=K τ(B \ensuremath{Q^{m-1}}X)=K v.
Apply (1) separately at each spectral value z of ΦX. Crucially the
linear term has zero total because

\begin{verbatim}
mean_i x_i Φσ_i = Φ^{k+1}(T)/(d t₀) = Φ^m(B)/(d t₀) = 0.
\end{verbatim}

Here \ensuremath{Q^{m}} is the self-adjoint tracial projection, hence so is \ensuremath{Φ^{m}}.
No simultaneous diagonalization is used. We obtain

\begin{verbatim}
Δ_k ≥ K v − D − mean_i [2J |x_i| + L x_i²].                     (5)
\end{verbatim}

Adding (4) and (5) gives the desired K v/2−D. Average over the m choices
of j and use Ψ₀=2 log d and Ψ\_m=0. Taking the supremum in s proves the
theorem, including v=1 by continuity along s increasing to one.

\section{Classical achievability by a shared
syndrome}\label{classical-achievability-by-a-shared-syndrome}

Logarithms in this section are in bits.

\subsection{The two-sided code}\label{the-two-sided-code}

Take a full-rank binary parity-check matrix H of size (n−k) by n.~A
syndrome leader \ensuremath{\ell}(s), denoted \texttt{l(s)} in plain-text formulas, is any fixed bit string with H\ensuremath{\ell}(s)=s. Write β\_j
for the mean of \((-1)^{\ell(s)_j}\) under uniform \(s\). Put L independent
n-bit uniform words X₁,\ldots,X\_L in a data block. After the last raw
bit arrives, choose \textbf{one} uniform syndrome S independent of all
words and retain

\begin{verbatim}
S,   W_i = X_i + l(HX_i + S)        (1 ≤ i ≤ L).
\end{verbatim}

Here + is binary vector addition. All H W\_i = S, so the cost is Lk+n−k
bits. When the block reaches its destination, independently sample L
fresh uniform syndromes M\_i and emit

\begin{verbatim}
Y_i = W_i + l(M_i).
\end{verbatim}

There are three simultaneous properties.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Uniformity.} Given S, all W\_i are independent uniform on the
  coset S, since each map from a fixed input coset is a translation.
  Each Y\_i given S is uniform on the whole cube, because its syndrome
  is now uniform and the content conditional on that syndrome is
  uniform. The pairs (X\_i,Y\_i) are independent given S.
\item
  \textbf{Cut independence.} For every cut between individual bits, in
  chronological order, the prefix of X and the suffix of Y are
  independent, and the latter is a uniform bit string. To prove this fix
  the cut. All complete raw words on the left and all complete output
  words on the right have a joint product uniform law independent of S.
  They are also independent of the pair from any straddling word, by
  conditioning on S. For that one word, averaging over S makes HX\_i+S
  uniform independent of X\_i. Hence Y\_i is obtained from X\_i by an
  additive noise vector independent of it. The output suffix within the
  word is uniform independent of its raw prefix, even when the noise
  coordinates are dependent. This proves the claim at every cut.
\item
  \textbf{Retention.} For bit j in any word, the conditional mean of its
  output sign given the entire raw block equals β\_j² times its input
  sign, since the two independent syndrome leaders have identical laws
  after averaging S. This remains true given the raw prefix through the
  bit, even though S will be chosen later. The average squared signal
  per bit is v\_C = (1/n) Σ\_j β\_j⁴.
\end{enumerate}

The common syndrome coordinates compression across all words while
remaining invisible in either full marginal. A fixed, unrandomized
syndrome at compression would in general fail the bit-level cut test.

\subsection{From blocks to a homogeneous exact-reset
chain}\label{from-blocks-to-a-homogeneous-exact-reset-chain}

Fix n and 0\textless λ≤1. For each large horizon m choose interval
length b=n⌊\ensuremath{m^{1/4}}/n⌋, K=b³ and A=m−K−b. Use independent Bernoulli
markers of probability p=1/b² at each integer tick. The most recent K
marker indicators decide whether an interval starts now. Start one if
the newest marker has age in \{b,2b,\ldots,K−b\}. Starts are at least b
ticks apart, even across a new marker. Once started an interval always
finishes, independent of subsequent markers.

Within a started interval use its first nL ticks for the above block,
L=⌊λ b/n⌋. The other births are blank. At all unassigned ticks births
are also blank. A block collects fresh independent fair raw bits as they
arrive, then compresses on the tick \textbf{following} completion before
accepting the next bit. This ensures the newest bit always exists in raw
form. The retained record then consists only of S and the L coset
indices. When its first bit reaches age A, decode the block jointly.
Transfer its first decoded sign into the terminal queue and transfer
each subsequent sign when its own age reaches A. Blank positions become
independent fresh fair signs upon entering the queue. At each tick
discard the sign reaching age m. Read the sign at age m−1, after the
tick has completed.

This prescription specifies a time-homogeneous Markov transition. A
state consists of the last K marker indicators, the list of interval
start ages strictly below A+b−1, each corresponding partial raw,
compressed, or partially decoded record, and the terminal vector of m−A
signs at ages A through m−1. Remove a start and its residual data once
the last cell of that interval enters the queue at age A+b−1. An absent
start means a blank. The data list only needs an undecoded record until
its expansion and the remaining suffix during transfer. Every random
draw is fresh. Use the stationary law induced by bi-infinite independent
innovations and restrict to its support.

\textbf{Full reset.} At tick m all births through tick zero have
expired. Every start at or before K has been removed from the state,
since its age is at least m−K=A+b. Starts later than K and the remaining
marker buffer are determined entirely by markers after time zero. A
start chosen no later than K can still contribute entries to the
terminal vector. Its surviving entries form a suffix, and their joint
law is uniform even given the initial state. For a block crossing tick
zero, the only data about it in the initial state are its raw prefix, so
property 2 applies. A block ending exactly at tick zero has no survivor.
For a block begun after zero all its raw bits are fresh. Blank fillings
are independent. More precisely, condition on the initial state and all
subsequent markers. The entries of the terminal vector originating from
removed intervals or blank births form independent fair signs
independent of all still listed data. Their positions are the complement
in that vector of the positions supplied by the still listed data
blocks, determined by the fresh markers. Overlap with a removed interval
cannot change any later start because the start rule already has minimum
spacing b. Thus the joint law of the whole state after m ticks is the
same from every supported initial state. Stationarity gives \(P^m=\mathbf{1}\pi\).
The deterministic readout is balanced.

\textbf{Signal.} At lag m−1 the observed birth occurred exactly at tick
zero. A data birth then has a known raw sign and position, and future
markers do not change its assigned block. Property 3 gives its
conditional output mean. The stationary fraction of ticks that are data
births is

\begin{verbatim}
q_m = nL Σ_{h=1}^{K/b−1} p(1−p)^{hb} → λ,
\end{verbatim}

by the geometric series and b p→0, Kp→∞. Every bit position occurs
equally often. Thus retention is q\_m v\_C. For any target v strictly
below λ v\_C and all sufficiently large m, independently flip each
terminal sign at entry with probability (1−√(v/(q\_m v\_C)))/2. This
preserves reset and balance and gives retention exactly v.

\textbf{Size.} At most ⌈m/b⌉+1 intervals occur in the list. Their ages
cost O((m/b+1)log m)=o(m) bits. K marker bits, m−A terminal bits, and
O(b) bits for the raw and partially emitted blocks cost o(m) in total.
All other intervals cost at most Lk+n−k bits each. Therefore

\begin{verbatim}
limsup log₂ |states| / m ≤ λ k/n.
\end{verbatim}

The count includes every clock and control register and upper bounds
H(π)/m as well. The syndrome, interval-list, and label costs are all
\(o(m)\).

\subsection{A strict finite-code witness and the asymptotic
curve}\label{a-strict-finite-code-witness-and-the-asymptotic-curve}

Set n=511. Take H with
columns all nonzero binary vectors of length 9, so k=502. Let \ensuremath{\ell}(0)=0 and
for each nonzero syndrome flip just the corresponding bit. Each
β\_j=255/256 and

\begin{verbatim}
502/511 < 123/125 < (255/256)⁴.
\end{verbatim}

Taking λ=1 gives exact retention 123/125 for all large m and rate
strictly below 123/125. The asymptotic claim uses the finite code
repeatedly with a growing number of words sharing a single syndrome.
Repeating a code with independent syndromes per word would pay for these
syndromes and fail.

For the full curve let 0\textless ρ\textless1/2. We need linear codes of
rate arbitrarily close from above to 1−h₂(ρ) with uniform-syndrome
leaders of average weight at most n(ρ+o(1)). Here h₂ denotes binary
entropy. Choose k/n→R, 1−h₂(ρ)\textless R\textless1. For an independent
uniform random binary n by k matrix G and uniform n-vector x, the
vectors x+Gu for distinct u are pairwise independent and uniform. The
number of these vectors of weight ⌊ρn⌋ has mean M=\ensuremath{2^{k-n}}
binom(n,⌊ρn⌋) growing exponentially (Stirling) and variance at most M.
Thus the probability of no such vector is at most 1/M. The probability
of deficient column rank is at most \ensuremath{2^{k-n}}. By averaging, for some
full-column-rank G the fraction of x with no such vector tends to zero.
Set ker H=image G and use minimum-weight leaders. Uniform x induces
uniform Hx, giving the claimed average weight bound. Jensen applied to
the fourth power yields

\begin{verbatim}
v_C ≥ (mean_j β_j)⁴ ≥ (1−2ρ−o(1))⁴.
\end{verbatim}

Write G₀(u)=1−h₂((1−\ensuremath{u^{1/4}})/2). For fixed 0\textless v\textless1
choose any u∈{[}v,1), then ρ slightly below (1−\ensuremath{u^{1/4}})/2, k/n
slightly above the entropy threshold, n large but fixed, and λ=v/u. The
strict slack makes q\_m v\_C\textgreater v for all sufficiently large m.
Taking these rate errors to zero after the horizon limit gives limsup
rate ≤(v/u)G₀(u). At u=1 use the identity code, approaching λ=v from
above for v\textless1. The endpoints use an immediate reset on a fresh
fair sign and the ordinary noiseless shift register. Thus the achievable
function is

\begin{verbatim}
min_{v≤u≤1} (v/u) G₀(u)             (v>0).
\end{verbatim}

This equals the lower convex envelope of \(G_0\). Indeed, for the
function \(f\) in the theorem, \(G_0(u)=f(u^{1/4})/\ln 2\).
The derivative of \(f(z)/z^4\) has the sign of
\(J(z)=z\operatorname{atanh}z-4f(z)\). Its derivative is
\(J'(z)=z/(1-z^2)-3\operatorname{atanh}z\). Since
\(J''(z)=(4z^2-2)/(1-z^2)^2\), \(J'\) decreases from zero and then
increases to infinity. Thus \(J\) has just one positive zero \(z_0\) in
\((0,1)\), and \(G_0\) is convex from \(u=z_0^4\) onward because its second
derivative has the sign of \(J'\). The tangent from the origin and the
branch of \(G_0\) thereafter give the greatest convex minorant.

\section{Two-sided triangular coding
lemma}\label{two-sided-triangular-coding-lemma}

Logarithms in this section are in bits.

Let 0\textless p\textless1/2 and 1−h₂(p)\textless r\textless1. For every
sufficiently large length L put k=⌊rL/2⌋. There exists a binary matrix G
of shape L by 2k with the following support rule. In row i, numbered 1
through L, the first bank has accessible columns 1 through ⌊ri/2⌋ and
the second bank has accessible columns 1 through ⌊r(L+1−i)/2⌋. Other
entries are zero. The uniform mean of the minimum Hamming weight in a
coset of image G is at most pL+o(L). Injectivity of G is unnecessary.

\textbf{Proof.} Independently choose all accessible entries as fair bits
and let x be an independent uniform L-bit string. Write I=1−h₂(p). A
string is good if in every interval J its weight differs from
p\textbar J\textbar{} by at most \ensuremath{L^{3/4}}. A vector of independent
Bernoulli(p) bits is good with probability tending to one by Hoeffding's
inequality and a union bound over at most L² intervals. Every good
string has Bernoulli(p) probability \(2^{-Lh_2(p)+O_p(L^{3/4})}\), by the whole-interval condition.
Consequently the uniform probability P of being good satisfies
\(P=2^{-LI+O_p(L^{3/4})}\). More generally, on any
fixed set of a coordinates, the probability that independent fair bits
have weight within 2\ensuremath{L^{3/4}} of pa is at most
\(2^{-aI+O_p(L^{3/4})}\). Indeed every such string has
Bernoulli(p) mass at least \(2^{-ah_2(p)-O_p(L^{3/4})}\), so
there are at most \(2^{ah_2(p)+O_p(L^{3/4})}\) of them. Both
estimates are uniform in the chosen set size.

Count messages u for which E\_u=x+Gu is good, with N the count and E
N=\ensuremath{2^{2k}}P. For a fixed ordered message pair write d=u+v. Since x is
independent uniform, E\_u is uniform independent of Gd. The rows where d
has no accessible nonzero entry form an interval J\_d (possibly empty).
This follows because in one bank access increases, in the other it
decreases. On that interval Gd vanishes and outside it Gd consists of
independent fair bits by row independence. For empty J\_d, E\_u and E\_v
are independent. For s=\textbar J\_d\textbar\textgreater0, conditional
on E\_u being good, its common segment with E\_v has weight within
\ensuremath{L^{3/4}} of ps. If E\_v is good its remaining L−s independent fair
bits must have weight within 2\ensuremath{L^{3/4}} of p(L−s). Hence

\begin{verbatim}
Pr(E_u,E_v good)/P² ≤ 2^{s I+O_p(L^{3/4})}.
\end{verbatim}

For uniform ordered message pairs the difference d is uniform. Fix an
interval {[}a,b{]} of length s\textgreater0. For J\_d to contain it, d
must vanish in the first ⌊rb/2⌋ columns of the first bank and in the
first ⌊r(L+1−a)/2⌋ columns of the second. The probability is at most
\ensuremath{2^{-r(L+s)/2+2}}. Thus

\begin{verbatim}
E N²/(E N)² ≤ 1 + L² max_{1≤s≤L} 2^{−r(L+s)/2+s I+O_p(L^{3/4})} = 1+o(1).
\end{verbatim}

The maximum exponent without the error is at most −L min(r/2,r−I), by
linearity in s. This includes equal messages and pairs with identical
codewords. The second-moment bound gives Pr(N=0)=o(1). For some fixed
matrix G the fraction of x with no good representative is o(1). Every
other x has a representative of weight at most pL+\ensuremath{L^{3/4}}. Even
charging weight L to failures gives the result, since uniform x induces
the uniform law on cosets. \hfill\ensuremath{\square}

If G is rank deficient, keep any maximal independent subset of columns
without changing the original slot indices; disabled slots contribute
zero columns. This preserves the support and cosets. Equivalently
include unused message bits as fresh uniform padding when an
implementation needs both banks to have exactly k slots. Choose a linear
complementary subspace to ker G for a deterministic right inverse on the
image, and sample the kernel part independently and uniformly. Each
image element then has exactly \ensuremath{2^{2k-rank G}} representatives.

\subsection{Shared triangular stacks at density
λ}\label{shared-triangular-stacks-at-density-ux3bb}

Fix 0\textless λ≤1 and
the same p,r. Prescribe a subset of active positions in \{1,\ldots,L\}
whose count in every interval J is λ\textbar J\textbar+O(\ensuremath{L^{4/5}}).
Use a left stack indexed by (i,column) and an independent right stack
indexed by (L+1−i,column). Slot capacities at a distance j are ⌊λrj/2⌋
in that bank. Each accessible entry is independent fair, with the two
infinite stacks sampled once and hence shared across all lengths. Only
rows in the active subset are used. The inactive pattern may be
deterministic or sampled independently of the entries. For a random
pattern satisfying the stated discrepancy eventually, the conclusion
below holds almost surely jointly in stacks and patterns.

The uniform average leader weight on the active coordinates is at most
(p+o(1)) times their number N=λL+O(\ensuremath{L^{4/5}}). To verify this, use
goodness on all intervals of the active sequence. The probability P
becomes \(2^{-NI+O_p(L^{3/4})}\). Define J\_d in the
physical order, including inactive positions for the support
calculation. If its length is s\textgreater0 the number of active
positions there is λs+O(\ensuremath{L^{4/5}}), forming a contiguous run in the
active order. Hence the joint probability ratio is ≤\(2^{\lambda sI+O(L^{4/5})}\). The fraction of message pairs with a given missing
interval of length s is ≤\ensuremath{2^{-λr(L+s)/2+2}}. Combining gives

\begin{verbatim}
E N_good²/(E N_good)² − 1 ≤ L² 2^{−λL min(r/2,r−I)+O(L^{4/5})},
\end{verbatim}

where N\_good counts good messages. For a random pair of stacks the
expected fraction of uncovered words is exponentially small in L. By
Markov's inequality the probability that this fraction exceeds 1/L is
summable, so almost surely the fraction is at most 1/L for all
sufficiently large lengths. Dependence between lengths is harmless here.
This argument also handles any prescribed subexponential list of
admissible patterns at each length by a union bound when the discrepancy
constant is uniform. It proves no simultaneous guarantee over
exponentially many adversarial patterns. Conditional on a pre-sampled
infinite pattern family satisfying eventual discrepancy, apply the same
argument with that family fixed, then integrate over it.

For example, one shared stack of independent activation variables per
edge position gives the required discrepancy if active decisions within
each fixed interval are independent Bernoulli(λ). Hoeffding and a union
bound give failure probability ≤2L² exp(−2\ensuremath{L^{3/5}}), which is
summable. The stacks of activation variables must be independent of the
matrix entries.

\section{Tracial quantum
achievability}\label{tracial-quantum-achievability}

Logarithms in this section are in bits.

\subsection{Claim}\label{claim}

Fix 0\textless p\textless1/2, 1−h₂(p)\textless r\textless1 and
0\textless λ≤1. For any fixed 0\textless v\textless λ\ensuremath{(1-2p)^{4}} and all
sufficiently large m, a \emph{single} bistochastic quantum transition Q
on d levels, applied at each tick, has full reset \ensuremath{Q^{m}}(U)=τ(U)I with a
balanced Hermitian sign X satisfying

\begin{verbatim}
τ[(Q^{m−1}X)²]=v,                 2 log₂ d ≤ m λ r+o(m).
\end{verbatim}

The controls, central factors and unused letters are all counted. This
gives a counterexample to the proposed linear law \(R=v\) (respectively
\(R=v/2\) physical qubits per step) whenever \(1-h_2(p)<(1-2p)^4\).
For example p=1/200, λ=1 and any v strictly between 0.955 and 0.960
admit some r\textless v. More generally let the target values tend to
their endpoints from within the inequalities. For each
v\textless\ensuremath{(1-2p)^{4}} this gives normalized upper rate
v{[}1−h₂(p){]}/\ensuremath{(1-2p)^{4}}.

The challenge is the \textbf{commutation rule}. Every sign must have the
same physical interactions with the other surviving signs at the
deadline, regardless of any obsolete block boundaries from the initial
state. The two one-sided triangular banks resolve this. Their
commutations depend solely on the separators \emph{between} the two
birth times.

\subsection{1. The clock and marker
window}\label{the-clock-and-marker-window}

Let b=⌊\ensuremath{m^{1/16}}⌋, h=b, K=b⁴, A=b⁷, M=b⁹ and W=3M. Consider the m
consecutive birth times in the state at time t, from t−m+1 through t.
Two independent Bernoulli processes are used.

\begin{itemize}
\tightlist
\item
  Put a separator in each boundary independently with probability
  \ensuremath{b^{-3}}. A boundary just before birth t is sampled when that birth
  arrives. A gap is a maximal uninterrupted interval of births within
  the window. Thus the first and last gaps may be truncated at the
  window edges.
\item
  Independently put a scheduling marker at each time with probability
  \ensuremath{b^{-8}}. Start a batch of A consecutive births at a time when the
  most recent such marker has age in A,2A,\ldots,M−A. A start remains
  binding irrespective of later markers. Starts are at least A apart,
  including across a marker. In a batch activate the jth birth iff
  ⌊λj⌋\textgreater⌊λ(j−1)⌋, counting from one. The fraction of all
  births in a batch tends to one. Indeed it is A times the sum of
  \(b^{-8}(1-b^{-8})^l\) over the prescribed ages,
  which tends to one by the geometric series. No birth outside a batch
  is active.
\end{itemize}

Keep the last M scheduling indicators and starts with ages less than
m−2M. Draw one independent uniform K-bit string S for each start at age
2A and retain it while the start is retained. This string is a common
source of syndrome randomness. No string is selected before its entire
batch has been born.

Store separator gaps of length strictly greater than h by their
endpoints, including the clipped long edge gaps, and the last h internal
separator indicators. This is a Markov summary. On dropping the leftmost
site a gap can only shrink or disappear. The last gap can grow, and the
first time it reaches h+1 its endpoints are determined by the recent
indicators. Omitted short gaps need no list. The summary at tick m
depends entirely on fresh internal separators. Complete gaps separated
from both window edges are recognized from their endpoints.

A gap of length L is usable if b²≤L≤K and it lies wholly inside a
started batch. Other gaps transmit no signal. For a random birth, the
chance of a short gap is at most b² \ensuremath{b^{-3}} by counting the next b²
boundaries, and that of a length over K is at most
\(2(1-b^{-3})^{\lfloor K/2\rfloor}\). The fraction within K of the
ends of a batch is O(K/A). Consequently the density of active births in
usable gaps tends to λ.

\subsection{2. Graph of signs}\label{graph-of-signs}

Put

\begin{verbatim}
k(i)=⌊λr min(K,(i−h)₊)/2⌋.
\end{verbatim}

Fix two independent binary stacks Lft(i,p'), Rgt(i,p') for 1≤p'≤k(i).
For i\textgreater h the arrays are the shared stacks from the triangular
coding section at index i−h, taking entries zero outside the permitted
slots. Values for i\textgreater K can be arbitrary within the stated
support. In a gap of length L, its ith raw row G\_i is the concatenation
of the two rows

\begin{verbatim}
Lft(i,·),       Rgt(L+1−i,·),
\end{verbatim}

padded to k(L) positions in each bank. For L≤h all rows have length
zero. When L\textgreater K, use the same rule. These oversized gaps
never transmit, but their pairing capacity must still be counted.

For later use, among active coordinates of each usable gap let G be the
restriction of this row matrix to those coordinates. The average minimum
weight of a representative of a uniform coset of image G is at most
(p+o(1)) times the number of active coordinates, uniformly over usable
gaps and batch offsets. To see this, use the middle L−2h sites as a
triangular code of that length with only the first ⌊λr(L−2h)/2⌋ slots of
each bank. Active counts on each interval have discrepancy at most one.
Omission of both end strips costs at most 2h in the weight and h/L→0.
Restricting available columns can only raise the minimum distance to the
code. Uniform inputs on the full active coordinates restrict to uniform
inputs on the middle ones. The number of possible active patterns for
length L as the batch phase varies is polynomial in L, since the
fractional phase is partitioned by at most L+1 rounding thresholds. Thus
a \emph{single} pair of stacks for all lengths and phases is available
by the shared stack lemma. It suffices separately for each b to have
uniform estimates on b²≤L≤K. Stacks on indices i−h shared within that b
are enough.

Associate two banks of k(L) commuting binary letters to each gap, with
the two banks also commuting within the gap. For each integer p'≥1, list
in temporal order the gaps with k(L)≥p'. The right letter p' in each
listed gap anticommutes with precisely the left letter p' of the next
listed gap, if present. No other pairs anticommute. Thus the graph is a
matching.

A gap at a given stage has either all these bank letters (compressed),
or some raw signs. A raw sign of coordinate i interacts as the product
given by the row G\_i on its two banks. Raw signs are independent
generators even if their rows are dependent, and signs in the same gap
commute. Interactions with other gaps are computed bilinearly modulo
two. The assigned signs generate an abstract finite-dimensional algebra
as described below.

For clarity, for two raw sites a\textless c in different gaps, let d be
the distance of a to the end of its gap, counting a, and e the distance
of c from the beginning of its gap, counting c.~Their commutation
exponent is

\begin{verbatim}
Σ Rgt(d,p') Lft(e,p')  mod 2,
\end{verbatim}

over p'≤min(k(d),k(e)) strictly larger than the capacities of all
intervening full gaps. In the same gap their exponent is zero. The
distances d,e and intervening capacities depend solely on the separators
between the two sites. If k(d)\textgreater0 or k(e)\textgreater0 the
respective gap is listed in the separator summary. Distinct sites with
an omitted short gap as an endpoint simply have zero exponent. The
identical argument with one bank letter at an interior endpoint uses the
corresponding unit row. In particular sliding the window, clipping old
and young gaps, coalescing a last gap with one new site or losing a
first gap, leaves \emph{all} interactions amongst surviving raw and
unchanged bank letters invariant. Gaps that are clipped at the edges
cannot be strictly intervening. This explains why an expired schedule
need not be stored to define the algebra.

\subsection{3. What the machine stores}\label{what-the-machine-stores}

At each tick a gap entirely in the central strip of ages W through m−W−1
is compressed. All compressed gaps are complete, since both window edges
lie outside. Allocate both banks, even to an unusable gap. For other
gaps keep a raw letter at every site of age less than W or at least m−W.
In a listed noncompressed gap of length L with h\textless L≤K keep every
raw site, including any lying in the central strip. Unlisted short gaps
contribute no raw sites in the central strip, since they have zero
capacity and no data. On crossing its boundaries, discard or
independently regenerate their sites as appropriate. As a gap grows past
K it still meets the young edge and has no central sites at that
instant. A gap shortening below K at the old edge has no central sites
then. A longer gap meeting the central strip contributes no raw sites
there. Its omitted sites have no data. At shift transitions an omitted
site can be discarded, or a raw site regenerated independently, if
needed. For every usable gap all its raw sites are therefore present
before compression and again after expansion. Gaps of length above K
that do happen to fit inside the strip carry only dummy banks, populated
by a trace reset.

\textbf{Algebra and dimension.} For n letters with prescribed
alternating binary commutation matrix B, take the complex star algebra
of ordered monomials of the n self-adjoint unitary generators with those
relations. Multiplication collects letters and signs by bilinearity. The
coefficient-of-identity trace makes these monomials orthonormal. For
instance the signed left multiplication operators on the monomial basis
give a faithful representation, so all \ensuremath{2^{n}} monomials are independent.
A binary change of basis splits B into rank(B)/2 hyperbolic pairs and
z=n−rank(B) radical vectors. This follows recursively by choosing a
nonorthogonal pair and subtracting its two pairings off all remaining
vectors. Choose scalar phases on the new monomials to make them
self-adjoint involutions. The resulting algebra is generated by
independent anticommuting pairs and z central signs, so is a sum of
\ensuremath{2^{z}} matrix algebras of size \ensuremath{2^{rank(B)/2}} with equal trace
weights, seen by using Pauli X and Z for each pair. It embeds
trace-preservingly into matrices of size \ensuremath{2^{(n+z)/2}}.

There are at most 2W+2K raw letters, since only two small gaps can
straddle the inner boundaries. The total number of bank letters is ≤λ r
m. Restricted to these bank letters the pairing is a matching with at
most 2k(K+h) unpaired endpoints, since compressed gaps are contiguous in
the ordered list and each capacity level has at most one unmatched left
and one unmatched right. Hence z≤2W+2K+2k(K+h). All algebras embed
trace-preservingly into the same power-of-two matrix size D with

\begin{verbatim}
2 log₂ D ≤ λ r m+O(W+K+1).
\end{verbatim}

For different states one can pad by identity factors and apply the
corresponding trace-preserving conditional expectation back onto the
subalgebra. Concretely this expectation deletes off-diagonal blocks and
averages the identity padding factors in normalized trace. Thus the
matrix size count holds uniformly in the schedule.

\subsection{4. Exact transitions and syndrome
randomness}\label{exact-transitions-and-syndrome-randomness}

We specify edge maps on observables, pulling the new state back to the
previous one given the timing labels at both ends of the edge. On each
edge, raw and bank letters persisting unchanged shift back to
themselves. At every tick one new independently fair raw letter is
introduced and the oldest letter is lost. Ignore forgotten inputs. An
independent fresh output is implemented by averaging its two sign flips
on pullback. Such twirls kill every monomial using that letter. These
rules are unital, completely positive and trace-preserving. Indeed sign
flips are automorphisms, and identifying surviving generators respecting
their relations is a star homomorphism. A signed monomial with a nonzero
exponent vector has normalized trace zero.

Consider a usable gap of length L with N active coordinates, whose
active row matrix is G. Write a vector of raw active bits as x, a vector
of 2k(L) bank bits as u, and view a syndrome map H as any surjection
with kernel image G. The function \ensuremath{\ell} selects a minimum-weight
representative of each syndrome. Write s for the initial N−rank(G) bits
of the batch string S. Conditional on the batch string, code the gap by

\begin{verbatim}
G u + l(s) = x + l(Hx+s),
\end{verbatim}

using a uniform preimage u. At expansion the active output bits are

\begin{verbatim}
y = G u + l(s) + l(z),
\end{verbatim}

with z a new uniform syndrome independent per gap. All inactive output
coordinates are independently fair. These two operations describe
classical stochastic channels on the respective commuting subalgebras.
Compression occurs as the youngest site reaches age W. Expansion occurs
as the oldest site reaches age m−W. Thus S is already selected at
compression and still present at expansion. At either event the whole
gap is available. Unusable gaps use independent fresh output at both
events. In particular the dummy banks in an overlong gap require no
missing raw inputs.

\textbf{Why these classical formulas are legitimate quantum edges.}
Compression first twirls bank characters by translations along ker G.
Only exponents in image Gᵀ survive. For q=Gᵀa the pullback is

\begin{verbatim}
(−1)^{a·[x+l(Hx+s)+l(s)]}.
\end{verbatim}

It is independent of the representative a. It has the right commutations
because the row a on the raw side has external action Gᵀa=q and every
character of Hx is central by GᵀHᵀ=0. The surviving characters multiply
correctly. Thus this is a star homomorphism on the surviving subalgebra
including all other letters, after the completely positive twirl. For
fixed s, uniform x gives uniform G u on image G (on each input syndrome
coset the map is a translation), and hence uniform u after kernel
averaging. This proves trace preservation including moments with outside
letters, which vanish whenever an unchanged outside exponent is nonzero.

At expansion each fixed z sends active characters to products of bank
letters of exponent Gᵀa times a scalar sign. Interactions are preserved
exactly on the active rows. First twirl all inactive output coordinates
so only these active characters matter. The substitution is a star
homomorphism on that subalgebra. Uniform u and independent z give
uniform y at fixed s, so averaging is trace-preserving. When different
gaps change stage on the same tick, the substitutions preserve their
mutual commutations by the same bilinear rule, and the local conditional
uniformities multiply. Equivalently perform each substitution through
intermediate mixed raw and bank algebras, removing the new raw outputs
by twirl first and operating separately on distinct gaps. Expiring
schedules and dropped positions never change a surviving commutation.

\subsection{5. Full algebra reset and
signal}\label{full-algebra-reset-and-signal}

Conditional on all separator and scheduling paths, the operators on any
one gap are commuting characters. The action on an ordered monomial,
written in chronological gap order and with each gap's letters adjacent,
is the ordered product of the single-gap pullbacks. This follows from
the homomorphisms above and independent conditional randomness. The
order is preserved and no reordering across distinct gaps is used. The
common S is conditioned on whenever its value is shared. If a new gap
has not yet closed, its raw signs still commute throughout the gap.
Clipping at the old edge changes none of their interactions with later
signs. On a single gap the input-output calculation is consequently
identical to the ordinary classical calculation with independent fair
incoming bits. An inactive or unusable output produces zero for any
monomial involving it, once that sign has undergone its independent
refresh.

State times run from 0 through m. An observable at time m may include a
label test and a monomial in the raw or compressed generators. The
labels then depend only on fresh scheduling variables. Indeed the
leftmost birth is at time 1, so the gap summary uses only boundaries
among fresh births. A stored batch start at that time has start time
\textgreater2M and depends on scheduling indicators after zero. Its
string, if already drawn, is also fresh.

A usable gap with births on both sides of time zero has only raw
coordinates at time zero and its surviving coordinates at tick m are all
expanded. Its length is ≤K and its batch began at most A ticks before
zero. Its S was not yet drawn at tick zero, and neither this S nor its
start remains in the tick-m labels. All its other batch companions that
survive at tick m are also expanded, since W\textgreater A. They have
entirely fresh raw inputs. Given S, these companions have uniform output
law independent of S. The same uniformity holds for all other wholly
fresh gaps, at whatever stage they are observed, also conditional on
their own S if applicable. Independently refreshed coordinates outside
usable gaps cause no dependence.

For the straddling gap average over the now-hidden uniform S. The
syndrome Hx+s is uniform independent of x, so the active coordinates
satisfy y=x+noise with noise independent of x. Thus the surviving output
suffix is uniform independent of the raw prefix, since the suffix of x
consists of independent fresh bits. This argument works for every
character, including every product in the suffix. If the straddling gap
is overlong or unused there is no surviving input influence. A
straddling overlong gap that never fit the central strip has lost all
old raw coordinates, and any surviving raw site is fresh or regenerated.

Thus every nonidentity ordered monomial at time m pulls back to zero,
even multiplied by a test on its final labels. A scalar test pulls back
to its stationary mean. The use of independent fair bits in the argument
is solely a calculation on a single commuting gap within the ordered
pullback. No joint distribution of incompatible observables is assumed.

With bilateral timing processes, restrict labels to their stationary
support with law π. Embed each conditional algebra into the common M\_D,
first projecting observables onto that algebra by the trace conditional
expectation. The homogeneous transition P on the direct sum over labels
is then unital and preserves ω, the π-weighted normalized trace, since
each conditional edge does. We proved \ensuremath{P^{m}}=Π\_ω exactly, where
Π\_ω(U)=ω(U)I.

\textbf{Signal.} Give each label the sign \(X\) of its oldest raw site.
This sign is balanced in each conditional trace. After \(m-1\) pulls
the observed birth was at time zero. For an active coordinate \(j\) of
a usable gap, the conditional bias is \(\beta_j^2\) times its raw sign,
where \(\beta_j=\mathbb E_s(-1)^{\ell(s)_j}\). The syndrome \(S\) was
drawn after its entire batch and independently of the incoming full raw
word. The two independent syndrome leaders produce this bias even at
each fixed raw word. Other cases contribute zero. Consequently
\(P^{m-1}X\) is the newest raw sign multiplied by the conditional mean
of \(\mathbf 1_{\{\text{active and usable}\}}\beta_j^2\) given the initial
labels. Activity is known at birth since the starting batch is already
determined. Denote the stationary active probability by \(a_m\to\lambda\).
By conditional Jensen and Cauchy,

\begin{verbatim}
ω[(P^{m−1}X)²] ≥ (E[1_{active and usable} β_j²])² / a_m
                 ≥ λ(1−2p)^4 − o(1).
\end{verbatim}

For the last step sum over complete usable gaps. The mean β\_j there is
at least 1−2p−o(1) uniformly by the leader weight bound, so the mean of
their squares is at least (1−2p)²−o(1). The active usable fraction tends
to λ. This stationary averaging can also be obtained by summing over the
possible gap lengths and positions and shifting each event to its gap
start. Crucially the first Jensen step conditions on activity, which is
known at the input even though some future separator data determining
β\_j are still random.

\subsection{6. Accounting and conversion to uniform
trace}\label{accounting-and-conversion-to-uniform-trace}

The label cost is sublinear even for the smallest stationary atom. Here
are explicit witnesses.

\begin{itemize}
\tightlist
\item
  In any separator string of length m−1, each listed gap is left exactly
  as is. Replace runs of omitted gaps by any tiling of the same length
  into pieces of length at most h, choosing as few as possible. Preserve
  the last h internal indicators by reinserting required separators and
  keeping the short piece meeting that buffer exactly as in the witness.
  Equivalently freeze all pieces intersecting the last h+1 sites before
  tiling the remaining runs of short pieces. This uses O(m/h+h+1)
  separators, since there are O(m/h) listed gaps. It leaves the summary
  unchanged.
\item
  For scheduling indicators take a history covering the retained starts
  and their M-step lookbacks. Group ones into clusters with successive
  spacings ≤A. Keep the first and last one of each cluster and thin the
  interior greedily by retaining the furthest following one at distance
  ≤A until reaching the last. Keep all ones in the final M sites. Before
  the last one of a cluster, all ages from its first one stay strictly
  below A. At a retained or removed original marker the same holds,
  because each interval has length at most A and its last site is a
  retained marker. Elsewhere the latest marker is unchanged. The
  procedure preserves the starts and final buffer. Every two greedy
  jumps together span more than A, and successive clusters are separated
  by more than A. It costs O(m/A+M+1) ones.
\item
  At most m/A+1 retained independent syndrome strings have to be
  specified. Their total length is O((m/A+1)K).
\end{itemize}

The negative log probability of the witness is at most

\begin{verbatim}
O((m/h+h+m/A+M+1) log b + m/b³ + (m/A+1) K) = o(m).
\end{verbatim}

Indeed each one costs O(log b), each zero O(\ensuremath{b^{-3}}) or less. Thus
min\_x π\_x ≥ \ensuremath{2^{-o(m)}}.

For completeness, apply a tracial rounding which does not add a tick.
Put α=1−\ensuremath{m^{-2}}, N=⌈m²/min\_x π\_x⌉ and n\_x=⌊Nπ\_x⌋. Use n\_x pure
labels of type x and N−Σ n\_x residual labels. Let ν be uniform
normalized matrix trace over the N labels. Map original observables to
pure labels unchanged by S₀, and to residual labels as the scalar mean
of their traces with weights proportional to Nπ\_x−n\_x. Define R₀ from
the new observables back by taking at x the α-weighted average on its
pure labels plus a scalar average of all label traces with weights
1/N−απ\_y/n\_y at pure labels of type y and 1/N at residual labels. Omit
residual provisions if there are none. These coefficients are
nonnegative since n\_x≥αNπ\_x, and the scalar weights sum to 1−α. The
maps are unital completely positive. Direct averaging gives νS₀=ω, ωR₀=ν
and R₀S₀=α id+(1−α)Π\_ω.

For \(U=S_0PR_0\), the identity
\[
 U^j=\alpha^{j-1}S_0P^jR_0+(1-\alpha^{j-1})\Pi_\nu
 \qquad(j\ge1)
\]
gives \(U^m=\Pi_\nu\). Give each pure label
the corresponding sign X and each residual label any balanced sign in
M\_D. Then R₀ applied to this readout gives αX. The squared signal at
m−1 is at least \ensuremath{α^{2m-1}} times the original, since n\_x/N≥απ\_x.
Insert the direct sum as diagonal blocks in M\_\{ND\}, projecting onto
diagonal blocks on input. Powers are unchanged under this embedding. The
resulting bistochastic channel satisfies the required rate since log₂
N=o(m). If its squared signal is v'\textgreater v, mix the channel with
complete depolarization, keeping the channel with probability
\((v/v')^{1/(2m-2)}\). This preserves full reset and sets the signal to
v exactly.

\section{Closing the rate and the
endpoints}\label{closing-the-rate-and-the-endpoints}

For \(0<v<1\), take \(u=\max(v,v_*)\) and active fraction
\(\lambda=v/u\). Choose \(p<(1-u^{1/4})/2\) approaching that number and
\(r>1-h_2(p)\) approaching that threshold. Thus \(\lambda(1-2p)^4>v\)
before either slack is removed. The constructions give exact \(v\) for
every sufficiently large horizon at classical rate at most
\(\lambda r+o(1)\), and at twice the physical quantum rate at most
\(\lambda r+o(1)\). First take the horizon limit and then remove the
slacks. The resulting value is \(\lambda f(u^{1/4})/\ln2=C(v)/\ln2\).
The two channels are not claimed to be the same across horizons.

At \(v=0\), a fresh balanced sign in a two-state register (or a qubit
depolarized each tick) suffices for all \(m\ge2\). At \(v=1\) the
classical shift of \(m\) independent fair signs suffices. For a quantum
device set \(n=\lceil m/2\rceil\) and let
\(\gamma_{2j-1}=Z^{\otimes(j-1)}\otimes X_0\otimes I^{\otimes(n-j)}\)
and \(\gamma_{2j}=Z^{\otimes(j-1)}\otimes Y_0\otimes I^{\otimes(n-j)}\)
on \(n\) qubits, with the usual Pauli matrices. These are pairwise
anticommuting Hermitian involutions. Each nonempty ordered monomial is
traceless: conjugate by one of its letters for even degree and by an
outside letter for odd degree (the total number is even). Different
ordered monomials are therefore trace-orthogonal and form a basis.
Assign \(m\) letters to ages \(0,\ldots,m-1\). Pull age \(j+1\) back to
age \(j\) and kill the output at age zero and any unused output letters.
The partial injection extends to a permutation of all \(2n\) letters. A
signed permutation is a trace-preserving star automorphism, and
averaging independent fair signs on unmatched outputs kills exactly the
monomials that contain an unmatched letter. Every nonidentity ordered
monomial is thus killed by step \(m\), and the oldest readout is still
an involution at step \(m-1\). This gives rate \(n/m\to1/2\).

As a finite control on the strict improvement, the binary Hamming code
of length \(511\) uses the empty and single-coordinate syndrome leaders.
The coordinate bias is \(255/256\); the verified rational comparison
\(502/511<123/125<(255/256)^4\) yields an asymptotic classical witness
below the proposed linear curve. This is only a control, not the proof
of the sharp curve.

\end{document}